\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[textwidth=6.04in,textheight=8.86in,centering,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{microtype,booktabs,tikz,fancyhdr,titlesec,caption}
\usetikzlibrary{arrows.meta,calc}
\usepackage[bookmarksnumbered]{hyperref}
\definecolor{deep}{HTML}{153E50}
\definecolor{teal}{HTML}{006865}
\definecolor{rust}{HTML}{9A401C}
\definecolor{grayline}{HTML}{667D83}
\hypersetup{colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=teal,
pdftitle={A vertical axis for the reciprocal at zero},
pdfsubject={Dimension and recovery from two-sided means. Research manuscript for review.},
pdfauthor={Luis Henrique Sacchi Guadagnin (originating ideas). Mathematical development and writing generated by OpenAI ChatGPT.},
pdfkeywords={two-sided limits, pole, Faber polynomials, optimal recovery, regularized limit}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\titleformat{\section}{\large\bfseries\color{deep}}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}{11pt plus 2pt minus 1pt}{7pt}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\FP}{\operatorname{FP}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\Pc}{\mathcal P}
\newcommand{\Dc}{\mathcal D}

\newcommand{\Ec}{\mathcal E}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\pp}{\pagebreak[4]}
\newcommand{\myquote}[1]{\par\smallskip\begingroup\leftskip=1.2em\rightskip=1.2em\noindent\itshape\color{deep}\textquotedblleft #1\textquotedblright\par\endgroup\smallskip}
\tikzset{ax/.style={->,>=Stealth,thin,deep},vct/.style={-{Stealth[length=2.1mm]},line width=1pt,teal},guide/.style={thin,densely dashed,grayline}}
\begin{document}
\thispagestyle{first}
\pdfbookmark[0]{A vertical axis for the reciprocal at zero}{start}
\begin{center}
{\small\scshape Research manuscript\quad $\cdot$\quad Revised 21 December 2026\par}
\vspace{13pt}
{\fontsize{21}{25}\selectfont\bfseries\color{deep} A vertical axis for the reciprocal at zero\par}
\vspace{4pt}
{\large\itshape Dimension and recovery from two-sided means\par}
\vspace{12pt}
{\large\scshape Luis Henrique Sacchi Guadagnin\par}
{\small Independent author, Washington, DC, USA\par}
\end{center}
\vspace{2pt}
\begingroup\small\leftskip=1.2em\rightskip=1.2em
\noindent\textsc{Abstract.}\enspace
Can the symbol $w=1/0$ describe a direction, and can the rule $w\cdot0=1$ be given a geometric meaning? Pairing the two sides of a reciprocal gives a vertical direction with zero mean. At a simple pole the symmetric mean removes the line spanned by $w$. Multiplying all differentiable representatives of a prescribed value by $w$ leaves one coefficient free. We ask how much of a polynomial in the reciprocal can be recovered by varying the pairing. If one polynomial of degree $2k+1$ has a finite paired mean in the limit, the full space of such polynomials through that degree has dimension $k+2$. All pairings preserving that space together determine exactly two coordinates. We identify the space using Faber polynomials and derive sharp error rates for recovering the remaining coordinates from measurements at finite distances.\par
\endgroup
\section{The proposed inverse}
\label{sec:idea}
Suppose we try to give the reciprocal at zero a name and require it to undo multiplication by zero. The proposal takes the form
\begin{equation}\label{eq:proposal}
             \frac{1}{0}\ \stackrel{?}{=}\ w,
          \qquad w\cdot 0\ \stackrel{?}{=}\ 1.
\end{equation}
Luis Henrique Sacchi Guadagnin, approaching the problem as a non-specialist in mathematics, asked whether a new symbol might serve here as $i$ serves in the equation $i^2=-1$. He wanted $w$ to retain both signs of infinity, with a mean of zero. He then asked whether the symbol could represent an axis and whether one could lose or gain a dimension by operating with it \cite{record}.

There is a short obstruction. In any ring with identity, distributivity gives $w0=w(0+0)=w0+w0$. Subtracting $w0$ gives $w0=0$. Thus \eqref{eq:proposal} would imply $1=0$. Adjoining $i$ entails no such contradiction. \emph{What must we keep about an approach to zero to recover the product one, and what disappears when we keep only the answer at zero?}

\topic{Outline}
Sections~\ref{sec:pair}--\ref{sec:relation} construct the axis and the operation that removes it. Sections~\ref{sec:tilt}--\ref{sec:fp} classify the information left by varying the two approaches to zero. Sections~\ref{sec:data}--\ref{sec:use} ask what an instrument could recover before taking the limit.

\medskip
\noindent{\small\textsc{Contributions.} Guadagnin supplied the originating ideas and questions. OpenAI's ChatGPT developed the mathematical formulation, statements, proofs, examples, checks, figures and exposition. Section~\ref{sec:scope} details this division of work.\par}
\smallskip
\noindent{\small\textit{Keywords.} Paired limits, projective line, finite parts, Faber polynomials, optimal recovery.\par}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 41A60. Secondary 41A05, 65D05.\par}

\pp
\section{Two infinities and a mean of zero}
\label{sec:pair}
For $h>0$, keep the readings on the left and right together. Use componentwise addition and multiplication, and identify a scalar $a$ with $a\cdot\one=(a,a)$. Put
\begin{equation}\label{eq:inverse}
 X_h=(-h,h),\qquad w_h=(-1/h,1/h),\qquad w_h X_h=\one .
\end{equation}
Both entries of $X_h$ tend to zero. The first entry of $w_h$ tends to $-\infty$ and the second to $+\infty$. The mean of the two finite readings is zero for every $h$. Saitoh \cite[Sec.~3]{saitohmeans} uses the same symmetric mean for inverse powers, distinguishing odd powers from even ones. Here we keep both readings and study what can be recovered as the pairing varies. This order of operations avoids assigning a value to $-\infty+\infty$.

The distinction is visible in the products. For any $a\in\R$,
\[
  (2w_h)X_h=2\cdot\one,\qquad (aw_h)X_h=a\one,\qquad
  w_h^2 X_h=w_h,\qquad w_h^2 X_h^2=\one .
\]
Replacing $X_h$ by $(0,0)$ makes each product zero. In particular, two pairs can both have mean zero and still have a product of mean one. Taking the mean discards information needed for multiplication.

The signs alone leave the mean undetermined. For any $c\in\R$, the readings $c-1/h$ and $c+1/h$ have those same limiting signs and mean $c$. They are readings of $1/x$ at $x=h/(ch-1)$ and $x=h/(ch+1)$.

\topic{The Cartesian plane of readings}
Guadagnin's next suggestion was geometric.
\myquote{My interpretation is now that $w$ represents the axis $y$ in the Cartesian plane.}
\noindent
For readings $(L,U)$ define Cartesian coordinates
\begin{equation}\label{eq:plane}
       M=\frac{L+U}{2},\qquad D=\frac{U-L}{2},
       \qquad (L,U)=(M-D,M+D).
\end{equation}
A constant has coordinates $(a,0)$, and $w_h$ has coordinates $(0,1/h)$. Thus $\R w_h$ is \emph{exactly the vertical axis} for every $h>0$. The vector changes length with $h$. Its line stays fixed. The projection onto $M$ has precisely this line as its kernel.

\begin{center}
\begin{tikzpicture}[x=8.6mm,y=7.1mm,font=\small]
 \begin{scope}
 \draw[ax] (-1.15,0)--(3.4,0) node[right] {$M$};
 \draw[ax] (0,-1.1)--(0,3.75) node[above] {$D$};
 \draw[vct] (0,0)--(0,3) node[left=3pt] {$w_h$};
 \draw[guide] (0,3)--(2,3)--(2,0);
 \draw[vct,deep] (0,0)--(2,0) node[below] {$2\cdot\one$};
 \fill[rust] (2,3) circle(2.2pt) node[right] {$2\cdot\one+w_h$};
 \node at (1.1,-1.55) {\footnotesize (a) Two independent coordinates};
 \end{scope}
 \begin{scope}[xshift=7.5cm]
 \draw[ax] (-1.25,0)--(3.35,0) node[right] {$M$};
 \draw[ax] (0,-1.1)--(0,3.75) node[above] {$D$};
 \draw[teal,line width=.9pt] (2,-1.0)--(2,3.65);
 \draw[vct,rust] (2,2.96)--(2,.18);
 \fill[rust] (2,3) circle(2.2pt) node[right] {$(2,3)$};
 \fill[deep] (2,0) circle(2.2pt) node[below right=2pt] {$(2,0)$};
 \node at (1,-1.55) {\footnotesize (b) One mean, a line of possible inputs};
 \end{scope}
\end{tikzpicture}
\captionof{figure}{At $h=1/3$, the pair $(-1,5)$ has coordinates $(2,3)$. Its mean agrees with the mean of every point on the vertical line through $(2,0)$.}
\label{fig:plane}
\end{center}
\noindent
A useful rescaling is $(M,hD)$. For a signal $b+a/x$ these coordinates give $(b,a)$ exactly, regardless of $h$. The diverging length in the original picture and the fixed coefficient in the rescaled one describe the same pair of readings.

\pp
\section{An axis, a motion and a direction}
\label{sec:motions}
What does multiplication do to the plane in Figure~\ref{fig:plane}? Normalize the vertical vector by setting $j=hw_h=(-1,1)$. Then $j^2=\one$. Every pair is $M\one+Dj$, with multiplication given by the split-complex algebra \cite{kisil}. The matrices for multiplication by $i$ on $\mathbb C$ and by $j$ on the pair plane are, respectively,
\[
       I_i=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
       \qquad J=\begin{pmatrix}0&1\\1&0\end{pmatrix},
       \qquad I_i^2=-I,\qquad J^2=I .
\]
Both carry the first unit vector to the second. Their second steps distinguish the two actions. In the complex plane, $i$ denotes a vector, $\R i$ the line it spans, and multiplication by $i$ a motion of the plane. The same distinctions apply to $j$.

\begin{center}
\begin{tikzpicture}[x=1.55cm,y=1.55cm,font=\small]
 \begin{scope}
 \draw[ax] (-1.64,0)--(1.69,0);
 \draw[ax] (0,-.36)--(0,1.55);
 \draw[guide] (1,0) arc (0:180:1);
 \draw[vct] (1,0) arc (0:85:1);
 \draw[vct,rust] (0,1) arc (90:174:1);
 \foreach \x/\y/\lab in {1/0/1,-1/0/{-1}}{\fill[deep] (\x,\y) circle (1.65pt) node[below] {$\lab$};}
 \fill[deep](0,1) circle (1.65pt) node[above right] {$i$};
 \node at (0,-.62) {\footnotesize (a) Two quarter turns};
 \end{scope}
 \begin{scope}[xshift=7.15cm]
 \draw[ax] (-.95,0)--(1.86,0);
 \draw[ax] (0,-.36)--(0,1.55);
 \draw[guide] (-.3,-.3)--(1.42,1.42) node[right] {\footnotesize $D=M$};
 \draw[vct] (1,0) to[bend right=27] (0.04,1);
 \draw[vct,rust] (0,1) to[bend right=27] (.96,0);
 \fill[deep](0,1) circle (1.65pt) node[above left] {$j$};
 \fill[deep](1,0) circle (1.65pt) node[below] {$\one$};
 \node at (.38,-.62) {\footnotesize (b) A reflection applied twice};
 \end{scope}
\end{tikzpicture}
\captionof{figure}{The arrows indicate successive images of the horizontal unit vector. Multiplication by $i$ sends $i$ to $-1$. Multiplication by $j$ sends $j$ back to $\one$.}
\end{center}
Multiplication by $w_h$ itself sends $(M,D)$ to $(D/h,M/h)$. Its determinant is $-1/h^2$. It reflects and rescales the plane, preserving its dimension. By contrast, allowing $a$ and $b$ to vary independently in $b\one+aw_h$ enlarges the space of constants from a line to a plane. Multiples $aw_h$ alone fill only the second line.

\topic{The ordinary Cartesian plane}
In a graph of $y=1/x$, the vertical axis is an asymptote. There is a different, precise sense in which the axis itself is a value. Write a quotient $y/x$ as the direction
\[
 (x,y)\longmapsto [x:y]=\R(x,y)\in\mathbb{RP}^1,\qquad (x,y)\ne (0,0).
\]
Here $\mathbb{RP}^1$ is the set of lines through the origin \cite{lozano}. The direction of $(x,1)$ tends from both sides to $[0:1]$, the entire vertical axis. Thus $1/0$ can label that direction, as can $2/0$ and $-1/0$. The origin determines no direction.

The fibers consist of punctured lines. Near the vertical direction the coordinate $x/y$ has nonzero derivative with respect to $x$, so the direction map has rank one there. Near any finite slope, $y/x$ gives the same rank. Passing to a direction loses one scale coordinate \emph{at every slope}. The projective point identifies the two ends. The ordered pair in \eqref{eq:inverse} distinguishes them.

\topic{Two uses of the word vertical}
In the reading plane the vertical axis is a family of signed pairs with a common mean. In the projective line it is a single point representing a family of proportional vectors. Confusing these objects would silently discard the very sign information that motivated $w$.

\pp
\section{Division at zero as a loss of one coordinate}
\label{sec:jets}
\myquote{Can we interpret that dividing by zero cuts one dimension? Furthermore, does multiplying by $w$ add one dimension?}
\noindent
Consider all first-order data of a differentiable function at zero. These data, called its first jet, consist of the two numbers $a=f(0)$ and $b=f'(0)$. For $x\ne0$,
\begin{equation}\label{eq:jet}
       f(x)=a+bx+o(x),\qquad
       \frac{f(x)}x=b+\frac{a}x+o(1).
\end{equation}
Write $w(x)=1/x$ on the punctured line. Identify expressions whose difference tends to zero. The quotient on the right of \eqref{eq:jet} then belongs to the plane $E=\R\one\oplus\R w$. Indeed $b+aw=o(1)$ forces $a=b=0$. The coefficient $a$ measures the strength of the pole, and $b$ is its finite part. At fixed $h$, the representative $b+aw$ has coordinates $(b,a/h)$ in Figure~\ref{fig:plane}.

\begin{prop}[Division and lifting]\label{p:lift}
Division by the varying input induces an isomorphism $T\colon(a,b)\mapsto b+aw$ onto $E$. The operation of retaining the symmetric value at zero,
\begin{equation}\label{eq:at0}
    D_0 f=\lim_{h\downarrow0}\frac12
      \left(\frac{f(-h)}{-h}+\frac{f(h)}h\right),
\end{equation}
factors as $C T$, where $C(b+aw)=b$. It drops one coordinate. Conversely, lifting any nonempty affine subspace $B\subseteq\R$ of possible finite answers to all compatible quotients gives
\[
       C^{-1}(B)=\{b+aw:b\in B,\ a\in\R\},
       \qquad \dim C^{-1}(B)=\dim B+1 .
\]
\end{prop}
\begin{proof}
Equation \eqref{eq:jet} proves the first assertion. The expression inside the limit in \eqref{eq:at0} is the central difference $(f(h)-f(-h))/(2h)$, which tends to $b$. The kernel of $C$ is $\R w$. Every fiber is a translate of that kernel, and its direction is independent of the constant direction.
\end{proof}

\noindent
For example, $x$, $1+x$ and $7+x$ all give the finite answer $1$. Their quotients are $1$, $1+w$ and $1+7w$. No calculation on the answer $1$ alone can identify the numerator. The inverse operation $b\mapsto b+\R w$ is a linear relation, here assigning a whole set of possible outputs to each input \cite{berger}. It gives an exact sense in which introducing $w$ adds an axis. Choosing the coefficient $a$ selects one point on the resulting line.

\topic{What the zero in the proposal can mean}
For $f(x)=x$, the pair of quotients is $w_h X_h=\one$ and $D_0 f=1$. For $f(x)=0$ it is zero and $D_0 f=0$. Both numerators take the value zero at the origin. A rule supplied only with that value cannot give both answers. The first-order data distinguish them.

\topic{Why the order matters}
Taking the class modulo $o(1)$ \emph{before} multiplication by $w$ identifies $x$ with $0$. Multiplication would then send equal classes to the distinct classes of $1$ and $0$. This is why the domain of $T$ retains terms through first order. Only after division may we discard a vanishing remainder.

\pp
\section{Multiplying incomplete data by the reciprocal}
\label{sec:relation}
Suppose only the value $a=f(0)$ is supplied. To multiply this information by $w$, take \emph{all} differentiable representatives with that value. Write $[g]$ for a function modulo $o(1)$ as $x\to0$ and define the set
\begin{equation}\label{eq:W}
       \mathcal W(a)=\{\,[f(x)/x]: f(0)=a,\ f\text{ differentiable at }0\,\}
                    =aw+\R\one .
\end{equation}
Here we identify constant classes with scalars. The last equality follows from \eqref{eq:jet}, since $f(x)=a+bx$ realizes every $b$. In particular,
\[
       \one\in\mathcal W(0),\qquad \mathcal W(0)=\R\one .
\]
This is a version of the initial proposal with a precise quantifier. \emph{Some} representative of zero gives one. Requiring \emph{every} representative to give one fails already for $f(x)=2x$. Supplying the slope $b=1$ selects the desired product uniquely.

There are now two ways to lose one coordinate. Besides the mean $C$ define $Z[g]=\lim_{x\to0}xg(x)$ on $E$. Then $Z(b+aw)=a$ and $\mathcal W=Z^{-1}$ as a relation. For fixed $a,b$ the two lines intersect at one point.
\[
       \underbrace{(aw+\R\one)}_{\text{known numerator value}}
       \ \cap\ 
       \underbrace{(b+\R w)}_{\text{known finite part}}
          =\{b+aw\}.
\]
Here $\mathcal W(a)$ frees a \emph{horizontal} coordinate. The inverse mean $C^{-1}(b)$ frees the \emph{vertical} one. They answer different questions about the same quotient.

\begin{prop}[One more free coefficient]\label{p:shift}
For $m\ge0$ let $\Pc_m$ be the space of polynomials $P(y)$ of degree at most $m$, read as functions $P(w)$ with $w=1/x$. On $\Pc_{m+1}$ multiplication by $x$ followed by passage modulo $o(1)$ gives
\[
 (Z_m Q)(y)=\frac{Q(y)-Q(0)}{y}\in\Pc_m .
\]
For every nonempty affine $B\subseteq\Pc_m$,
\begin{equation}\label{eq:extended}
    Z_m^{-1}(B)=\{\,b+yP(y):b\in\R,\ P\in B\,\},
      \qquad \dim Z_m^{-1}(B)=\dim B+1 .
\end{equation}
\end{prop}
\begin{proof}
A polynomial in $1/x$ tending to zero must be identically zero, so these spaces have dimensions $m+1$ and $m+2$. In $xQ(1/x)$ only the term $xQ(0)$ vanishes. The remaining polynomial is $Z_m Q$ evaluated at $1/x$. The equation $Z_m Q=P$ has precisely the solutions $Q=b+yP$. Multiplication by $y$ is injective and its image contains no nonzero constant. Thus $b$ contributes exactly one independent parameter.
\end{proof}

\noindent
The freedom of the lift accounts for the gain in dimension. Choosing the single product $yP$ sets $b=0$ and preserves dimension. The symbol $Q(0)$ denotes evaluation of the polynomial at $y=0$, never evaluation of $1/x$ at $x=0$.

\pp
\section{Which line does the mean erase?}
\label{sec:tilt}
For any two inputs $x_-<0<x_+$ approaching zero, write their reciprocals as
\begin{equation}\label{eq:change}
   1/x_-=s-r,\qquad 1/x_+=s+r,\qquad r\longrightarrow\infty .
\end{equation}
Here $r$ is a half-gap in \emph{reciprocal} coordinates. The center $s$ may depend on $r$. A pairing consists of such choices with $r-|s|\to\infty$. All our limit statements also hold along sequences. For a polynomial $P$ in one real variable $y$ define
\[
 A_{s,r}P=\tfrac12\{P(s-r)+P(s+r)\}.
\]
This is the observed mean of $P(1/x)$ at the two inputs. Adding an $o(1)$ remainder to the signal leaves all finite limits unchanged.

\begin{prop}[The simple pole]\label{p:simple}
Every linear rule on $E$ that agrees with evaluation on constants is $C_c(b+aw)=b+ca$ for a unique $c\in\R$. It is realized by any pairing with $s\to c$. Its kernel is $\R(w-c\one)$. The unique such rule invariant under interchange of the two sides $x\mapsto -x$ is $C_0$.
\end{prop}
\begin{proof}
For the given rule $L$, put $c=L(w)$. By linearity, $L(b+aw)=b+ac$. The mean of $b+ay$ is $b+as$. Reflection changes $w$ to $-w$, so invariance forces $c=-c$. The formula gives the kernel and proves that $C_0$ is invariant.
\end{proof}

Two different centers already recover the entire plane. If $v_i=C_{c_i}(b+aw)$ with $c_1\ne c_2$, solving for their common input gives
\[
     a=\frac{v_2-v_1}{c_2-c_1},\qquad
     b=\frac{c_2v_1-c_1v_2}{c_2-c_1}.
\]
Does a larger collection of centers recover all higher powers?

\topic{The first obstruction}
For $P(y)=b+ay+dy^3$ the exact mean is
\begin{equation}\label{eq:cubic}
       A_{s,r}P=b+as+d(s^3+3sr^2).
\end{equation}
When $d\ne0$, a fixed nonzero center gives a divergent answer. Taking $s=u/r^2$ gives a limit $b+3ud$ for each real $u$. The coefficient $a$ disappears for every $u$. In fact finiteness forces $s=O(r^{-2})$ since $|a+d(s^2+3r^2)|\ge 3|d|r^2-|a|$. Then $sr^2$ must converge. Thus \emph{every} pairing giving a finite limit for the cubic misses the linear coefficient.

\topic{The geometry of a small displacement}
For a constant reciprocal center $s=c$, let $h=1/r$. The physical inputs satisfy
\[
             x_\pm=\frac{\pm h}{1\pm ch}=\pm h-ch^2+O(h^3).
\]
They differ from the symmetric locations by a common displacement to second order. For a simple pole this displacement tilts the kernel from $\R w$ to $\R(w-c\one)$. For the cubic, $s=u/r^2$ instead gives $x_\pm=\pm h-u h^4+O(h^7)$. The finer scale needed for cancellation explains why the linear term becomes invisible.

\pp
\section{A classification of finite paired means}
\label{sec:class}
For a pairing as in \eqref{eq:change}, let $\Dc_m(s)$ consist of the $P\in\Pc_m$ for which $A_{s,r}P$ has a finite limit. Write $L_sP$ for this limit, with $s$ denoting the whole pairing, including its radii. Both the domain and the value can change with the pairing. We classify them simultaneously. If a polynomial has positive even degree, its two tails diverge with the same sign. Thus, whenever a domain contains nonconstant polynomials, its largest degree is odd.

\begin{thm}[Common domain and rank]\label{t:rank}
Let $m=2k+1$, $k\ge0$. The following conditions are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item[$\mathrm{(i)}$] Some polynomial of degree exactly $m$ belongs to $\Dc_m(s)$.
\item[$\mathrm{(ii)}$] There are real $c_0,\ldots,c_{k-1}$ and $u$ such that
\begin{equation}\label{eq:schedule}
     s=\sigma(r)+u r^{-2k}+o(r^{-2k}),\qquad
     \sigma(r)=\sum_{j=0}^{k-1} c_j r^{-2j}.
\end{equation}
\end{enumerate}
For $k=0$ the empty sum is zero. For fixed $\sigma$ the domain is a space $\Dc_\sigma$ of dimension $k+2$, independent of $u$. It has a monic basis $1,F_1,F_3,\ldots,F_m$, with $\deg F_d=d$, in which
\begin{equation}\label{eq:main}
 L_s\bigg(b_0+\sum_{\substack{1\le d\le m\\d\ {\rm odd}}}b_d F_d\bigg)
         = b_0+m u b_m .
\end{equation}
Any two pairings admitting the same polynomial of degree $m$ have the same $\sigma$. All limit functionals on this common domain obtained by varying the pairing span a space of dimension exactly two.
\end{thm}

\begin{proof}[Proof of necessity]
For $k=0$ the mean of a nonconstant linear polynomial converges exactly when $s$ does. Suppose $k\ge1$. Write $P(y)=a_my^m+a_{m-1}y^{m-1}+\cdots$ with $a_m\ne0$, and assume $A_{s,r}P\to\ell$. Any cluster point $v$ of $s/r\in(-1,1)$ satisfies
\[
       (v-1)^m+(v+1)^m=0,
\]
by division by $r^m$. The left side is strictly increasing and vanishes at zero. Hence $s/r\to0$. The binomial formula now gives
\[
 r^{1-m}A_{s,r}P=(ma_m+o(1))s+a_{m-1}+o(1).
\]
Indeed the remaining terms of degree $m$ contribute $s\,O((s/r)^2)$, and terms of degree at most $m-2$ contribute $O(1/r)$. It follows that $s$ is bounded and tends to $-a_{m-1}/(ma_m)$.

Put $t=r^{-2}$. Averaging cancels odd powers of $r$, so $H(t,z)=t^k A_{z,1/\sqrt t}P$ extends to a polynomial with
$H(0,z)=ma_m z+a_{m-1}$. The nonzero slope determines the remaining orders.

\pp
\noindent
By the implicit function theorem there is a real analytic $q(t)$ near zero with $H(t,q(t))=0$ and $q(0)=-a_{m-1}/(ma_m)$. The mean value theorem in the second variable gives
\[
     s-q(t)=\frac{t^k(\ell+o(1))}{ma_m+o(1)} .
\]
Taylor expansion through $t^k$ proves \eqref{eq:schedule}. All coefficients below $t^k$ depend only on $P$. This proves the assertion about two pairings with a common witness.
\end{proof}

\topic{A basis adapted to the pairing}
The remaining argument uses the classical Faber polynomial construction \cite{jung}. Form the finite Laurent polynomial
\[
             \Psi(z)=z+\sigma(z)=z+\sum_{j=0}^{k-1}c_j z^{-2j}.
\]
For $d\ge1$ let $F_d$ be the unique monic polynomial of degree $d$ such that
\begin{equation}\label{eq:faber}
            F_d(\Psi(z))=z^d+O(z^{-1})\qquad (|z|\to\infty).
\end{equation}
Take $F_0=1$. Starting with $\Psi(z)^d$, subtract suitable multiples of $\Psi(z)^{d-1},\ldots,1$ in descending order to remove the powers $z^{d-1},\ldots,z^0$. Each step has leading coefficient one. This proves existence and uniqueness and gives an algorithm requiring only polynomial arithmetic.

\begin{proof}[Proof of sufficiency and rank]
Write $P=\sum_{d=0}^m b_d F_d$. Since $\Psi(\pm r)=\sigma(r)\pm r$, the average of the expansions \eqref{eq:faber} is
\[
      A_{\sigma(r),r}P=b_0+\sum_{j=1}^k b_{2j}r^{2j}+O(r^{-2}).
\]
All odd powers, including the term in $r^{-1}$, cancel. For bounded $z$ the derivative $A_{z,r} P'$ of the mean with respect to its center is $m b_m r^{2k}+o(r^{2k})$ uniformly. This also holds for $k=0$, with equality in the leading term. Moving the center by \eqref{eq:schedule} therefore adds $m u b_m+o(1)$.

A finite limit exists exactly when every positive even coefficient in this basis is zero. This proves sufficiency, the dimension count and \eqref{eq:main}. Each real $u$ occurs by using \eqref{eq:schedule} with zero remainder. Taking $u=0$ and $u=1$ gives two independent functionals, and every other limit is a linear combination of these. Necessity excludes any other centers on this domain.
\end{proof}

\topic{How much remains invisible}
The joint kernel of all these limits is $\Span\{F_1,F_3,\ldots,F_{m-2}\}$, interpreted as zero if $m=1$. It has dimension $k$. Even an unlimited number of limiting averages cannot distinguish a signal from that signal plus any element of this kernel.

\topic{The case of exact symmetry}
For $\sigma=0$, $F_d(y)=y^d$. The domain consists precisely of a constant plus an odd polynomial. The usual equal-distance mean reads the constant. Varying the last admissible shift reads just one more coefficient, that of the highest power. The inability to recover intermediate powers is already present in the cubic of \eqref{eq:cubic}.

\pp
\section{The rank bound beyond polynomials}
\label{sec:tails}
The bound of two has a simple analytic explanation. Moving a pair changes both readings. If the changes in every signal are asymptotically proportional to the change in one reference signal, moving the center supplies at most one extra coordinate.

\begin{prop}[Comparison along common radii]\label{p:tail}
Let $V$ be a real vector space of functions differentiable on both tails of the line. Suppose $P\in V$ has $P'>0$ on both tails and that for each $F\in V$ the following two limits exist, are finite and coincide.
\[
        \lim_{y\to+\infty}\frac{F'(y)}{P'(y)}
        =\lim_{y\to-\infty}\frac{F'(y)}{P'(y)}=\gamma(F).
\]
Use a common sequence $r_n\to\infty$ and any collection of center sequences $s=(s_n)$ with $r_n-|s_n|\to\infty$ for which every $F\in V$ has a finite paired limit $L_sF$. For any two such sequences $s,t$,
\begin{equation}\label{eq:compare}
       L_sF-L_tF=\gamma(F)(L_sP-L_tP).
\end{equation}
In particular the span of all the limit functionals has dimension at most two.
\end{prop}
\begin{proof}
For $H=F-\gamma(F)P$ and any $\delta>0$, one has $|H'|\le\delta P'$ sufficiently far out on either tail. The intervals with endpoints $s_n\pm r_n$ and $t_n\pm r_n$ for each fixed sign lie on those tails for all large $n$. The mean value theorem applied to $H$ relative to $P$ bounds each increment of $H$ in absolute value by $\delta$ times the corresponding absolute increment of $P$. The latter increments before taking absolute values have the same sign, as $P$ is increasing on both intervals. Hence
\[
   |A_{s_n,r_n}H-A_{t_n,r_n}H|
      \le \delta\,|A_{s_n,r_n}P-A_{t_n,r_n}P| .
\]
Taking limits and then sending $\delta$ to zero proves \eqref{eq:compare}. Fixing $t$ puts all $L_s$ in the span of $L_t$ and $\gamma$.
\end{proof}

\topic{Real orders}
For a finite span of a constant and odd functions
$\operatorname{sgn}(y)|y|^\alpha(\log|y|)^p$ on $|y|>1$, with $\alpha>0$ and $p$ a nonnegative integer, use the largest exponent $\alpha$ and then the largest $p$ at that exponent. Its derivative is eventually positive and dominates the others by direct differentiation. The rank bound applies whenever the means converge on that span. In the polynomial case one can take $P=F_m$.

\topic{An oscillatory counterexample}
Take $V=\Span\{1,y,\sin y\}$ and $r_n=2\pi n$. A constant center $s$ gives the row $(1,s,\sin s)$. The three centers $0,\pi/2,\pi$ give a matrix of determinant $-\pi$, hence rank three. Here $(\sin y)'$ has no limit relative to the derivative of $y$. In the original variable the extra signal is $\sin(1/x)$.

\noindent
The common choice of radii matters in this argument. It allows us to compare two pairs by moving both ends through the same displacement. Theorem~\ref{t:rank} needed no such restriction because a single polynomial of highest degree fixed the expansion of the center up to its final coefficient.

\pp
\section{What changes if divergent terms may be removed?}
\label{sec:fp}
The rank in Theorem~\ref{t:rank} concerns raw paired means with finite limits. One might instead expand a divergent expression in a chosen local coordinate and keep its constant term. We call this its \emph{finite part} in that coordinate. For meromorphic functions this is Galapon's regularized limit \cite{galapon}. The rule gives, for instance,
\[
       \FP_x(x^{-3}+x^{-2}+7)=7 ,
\]
whereas the equal-distance mean is $h^{-2}+7$. Removing powers before taking a limit is a substantial change to the measurement.

Even the choice of coordinate matters. Write $x=\phi(t)=t/(1+ct)$ near zero. Then $1/\phi(t)=1/t+c$. Thus a change with $\phi(0)=0$ and $\phi'(0)=1$ already realizes every rule of Proposition~\ref{p:simple}. The higher-order analogue gives a useful contrast with Theorem~\ref{t:rank}.

\begin{prop}[Freedom of the finite part]\label{p:fp}
Given any linear functional $\ell$ on $\Pc_m$ with $\ell(1)=1$, there is a real analytic change of coordinate $x=\phi(t)$ fixing zero with derivative one such that
\begin{equation}\label{eq:freedom}
                \FP_t\,P(1/\phi(t))=\ell(P)\qquad(P\in\Pc_m).
\end{equation}
\end{prop}
\begin{proof}
Let $\lambda_j=\ell(y^j)$ and prescribe the inverse coordinate $t=\psi(x)$ by
\[
         \psi(x)=x\exp\bigg(\sum_{j=1}^m\frac{\lambda_j}{j}x^j\bigg).
\]
It has an analytic inverse near zero since $\psi'(0)=1$. Write $\Res_x$ for the coefficient of $x^{-1}$ in a Laurent series. The change of variables for residues \cite[Thm.~4.1.1]{gessel} yields
\begin{align*}
  \FP_t P(1/\phi(t))
     &=\Res_t \frac{P(1/\phi(t))}{t}
       =\Res_x P(1/x)\frac{\psi'(x)}{\psi(x)}\\
     &=\Res_x P(1/x)
         \left(\frac{1}{x}+\sum_{j=1}^m\lambda_j x^{j-1}\right)=\ell(P).
\end{align*}
For completeness, the substitution follows by checking each monomial $t^n$. For $n\ne-1$, $\psi^n\psi'$ is the derivative of $\psi^{n+1}/(n+1)$ and has residue zero. For $n=-1$, $\psi'/\psi$ has residue one. Only finitely many negative powers occur.
\end{proof}

\noindent
Choose $\ell$ first to read the constant and then to read the constant plus each individual coefficient. Subtraction recovers every coefficient from $m+1$ finite parts. This statement presupposes access to Laurent expansions. An instrument reporting only ordinary limiting means cannot perform the required subtractions. The distinction explains how the two-coordinate bound and full recovery can coexist.

\pp
\section{Measurements before the limit}
\label{sec:data}
Consider the two signals $P(y)=2+3y-y^3$ and $Q(y)=2-y^3$. By \eqref{eq:cubic}, every pairing with a finite limiting mean for one gives the same limit for the other. Yet at $s=1/r^2$ the two measured means differ by $3/r^2$. At $r=10$ the gap is $0.03$. At $r=100$ it is $0.0003$. The question of dimension has become a question of precision.

Fix $\sigma$ as in \eqref{eq:schedule}, assume it is known, and use the exact centers
\begin{equation}\label{eq:measurement}
    A(r,u)P:= A_{\sigma(r)+u r^{-2k},r}P,\qquad
    R\le r\le 2R,\qquad |u|\le1 .
\end{equation}
Here $R$ is large, so the two inputs have opposite signs. We assume the exact polynomial model throughout Sections~\ref{sec:data}--\ref{sec:example}. A remainder tending to zero can dominate the small terms we now seek to measure. The experimenter chooses each $(r,u)$ and receives one mean with an additive error of absolute value at most $\varepsilon$. These are deterministic error bounds. Repetition need not reduce the error. We restrict $P\in\Dc_\sigma$ by $\|P\|=\max_d|b_d|\le1$ in the basis of Theorem~\ref{t:rank}.

\topic{The coefficients of the measurement}
Let $[z^a]$ denote extraction of the indicated Laurent coefficient. For $0\le j\le k$ define linear functionals on $\Dc_\sigma$ by
\begin{equation}\label{eq:rows}
      B_j(P)=[z^{-2j}]P(\Psi(z)),\qquad
      G_j(P)=[z^{2k-2j}]P'(\Psi(z)).
\end{equation}
The prime means differentiation of $P$ before substitution. Put
\[
        E_{-1}=\{0\},\qquad E_j=\Span\{B_i,G_i:0\le i\le j\}
                             \subseteq\Dc_\sigma^* .
\]
The spaces $E_j$ describe what can be read from progressively smaller terms of the means. In particular $B_0(P)=b_0$ and $G_0(P)=m b_m$.

\begin{lemma}\label{l:exp}
Uniformly for the choices in \eqref{eq:measurement} and $\|P\|\le1$,
\begin{equation}\label{eq:exp}
   A(r,u)P=\sum_{j=0}^k r^{-2j}(B_j(P)+uG_j(P))+O(R^{-2k-2}).
\end{equation}
Moreover $E_k=\Dc_\sigma^*$.
\end{lemma}
\begin{proof}
At $u=0$, averaging keeps exactly the even powers in $P(\Psi(z))$. The term linear in the displacement is $u r^{-2k}$ times the even part of $P'(\Psi(z))$ at $z=r$. This gives the displayed coefficients. For $k\ge1$ the second derivative of the mean in a bounded center is $O(r^{2k-2})$, since $P''$ has degree at most $2k-1$ and the leading odd power cancels. The quadratic remainder is $O(r^{-4k} r^{2k-2})$. For $k=0$ the formula is exact. All bounds are uniform because the coefficient unit ball is compact and only finitely many Laurent coefficients occur.

Finally, $G_j$ vanishes on each $F_d$ of degree below $m-2j$, and $G_j(F_{m-2j})=m-2j$. These rows are triangular on the odd basis vectors. Together with $B_0$ they span the dual.
\end{proof}

\pp
\section{The precision needed to recover a coordinate}
\label{sec:perf}
For a nonzero linear target $\ell$ on $\Dc_\sigma$, define
\[
      \nu(\ell)=\min\{j:\ell\in E_j\}.
\]
Given a finite list $\mathcal S=((r_i,u_i))_{i=1}^N$ allowed by \eqref{eq:measurement}, write $A_{\mathcal S}P=(A(r_i,u_i)P)_i$. The smallest worst-case error for estimating $\ell(P)$ is
\[
 \Ec_\ell(R,\varepsilon)=
 \inf_{\mathcal S,T}\ 
 \sup_{\substack{\|P\|\le1\\\|e\|_\infty\le\varepsilon}}
       |T(A_{\mathcal S}P+e)-\ell(P)| .
\]
The infimum allows any finite list chosen before observation and any estimator $T\colon\R^N\to\R$. Write $\asymp$ for two bounds by positive constant multiples, with constants independent of $R$ and $\varepsilon$.

\begin{thm}[Sharp recovery rates]\label{t:rates}
For fixed $m,\sigma,\ell$, all sufficiently large $R$ and every $\varepsilon\ge0$,
\begin{equation}\label{eq:rate}
        \Ec_\ell(R,\varepsilon)\asymp
                 \min\{1,\varepsilon R^{2\nu(\ell)}\}.
\end{equation}
One choice of $k+2$ settings $(r_i,u_i)=(R\lambda_i,u_i)$ with fixed $\lambda_i\in[1,2]$ attains the upper bounds for all targets. This many scalar means are necessary for noiseless identification of the whole polynomial.
\end{thm}
\begin{proof}
Put $n=\nu(\ell)$. Since $\ell\notin E_{n-1}$, finite-dimensional linear algebra gives a unit vector $P_*$ annihilated by $E_{n-1}$ with $\ell(P_*)\ne0$. By \eqref{eq:exp}, $|A(r,u)P_*|\le C R^{-2n}$ uniformly, with $C>0$. The two inputs $\pm\delta P_*$, where $\delta=\min(1,\varepsilon R^{2n}/C)$, both permit the zero observation vector for every list. Their target values are opposite. At least one error is at least $\delta|\ell(P_*)|$.

For the upper bound, extend a basis successively along the chain $E_{-1}\subseteq E_0\subseteq\cdots\subseteq E_k$. Call the resulting basis of the dual $h_i$ and record $n_i=\nu(h_i)$. Let $p_i$ be the dual vectors in $\Dc_\sigma$, so that $h_j(p_i)=\delta_{ij}$. For each $i$,
\[
   R^{2n_i} A(R\lambda,u)p_i\ \longrightarrow\
   g_i(\lambda,u)=\lambda^{-2n_i}
           \{B_{n_i}(p_i)+uG_{n_i}(p_i)\}.
\]
The functions $g_i$ are linearly independent. Distinct levels have different powers of $\lambda^{-2}$. Within a level $j$, the images of $B_j,G_j$ span $E_j/E_{j-1}$. Hence a combination of the $p_i$ at that level annihilating both rows annihilates $E_j$ and has all its coefficients zero.

Choose $k+2$ evaluation points where the matrix of the $g_i$ is invertible. Such a list exists because otherwise the span of all evaluation rows would be proper, contradicting independence.

Put $M_R=(A(R\lambda_j,u_j)p_i)_{j,i}$ and $D_R=\operatorname{diag}(R^{2n_i})$. Then $M_R D_R$ has a uniformly bounded inverse for large $R$. Applying $D_R(M_R D_R)^{-1}$ to the noisy vector recovers each $h_i(P)$ with error at most $C'\varepsilon R^{2n_i}$. Only levels at most $n$ enter $\ell$. The zero estimator gives the constant bound. Finally, fewer than $k+2$ scalar means give a nontrivial kernel by rank-nullity.
\end{proof}

\noindent
To obtain the points constructively, take $k+1$ distinct values of $\lambda$ and both $u=\pm1$. Any combination of $g_i$ vanishing on this grid is zero, by interpolation of two polynomials in $\lambda^{-2}$ of degree at most $k$. Retain any $k+2$ independent rows of this limiting matrix.

\pp
\section{How many coordinates appear at each order?}
\label{sec:generic}
The dimensions of the spaces $E_j$ govern how many independent quantities can be recovered at each precision. Call a statement \emph{generic} in $(c_0,\ldots,c_{k-1})$ if it holds outside the zero set of a nonzero real polynomial. This qualification concerns the specified family of centers and their associated signal spaces.

\begin{thm}[Ranks through successive orders]\label{t:generic}
For $0\le j\le k$,
\begin{equation}\label{eq:generic}
 j+2\ \le\ \dim E_j\ \le\ \min(2j+2,k+2).
\end{equation}
All lower bounds hold with equality when $\sigma=0$. Generically all upper bounds hold with equality simultaneously.
\end{thm}
\begin{proof}
The independent rows $B_0,G_0,\ldots,G_j$ give the lower bound. Counting rows and columns gives the upper one. For $\sigma=0$ all $B_i$ with $i>0$ vanish.

Fix $j$ and put $q=\min(j,k-j)$. The gap between the bounds is $q$. If $q>0$, consider the particular choice $\Psi(z)=z+z^{-2q}$. It is allowed because $1\le q\le k-1$. For $0\le h<q$ the polynomials $F_{2h+1}(y)=y^{2h+1}$ already satisfy \eqref{eq:faber}, as
\[
   (z+z^{-2q})^{2h+1}
    =z^{2h+1}+(2h+1)z^{2h-2q}+O(z^{-2q-3}).
\]
On these $q$ polynomials, $B_0$ vanishes and every $G_i$ with $i\le j$ vanishes by degree, since $2q-1<m-2j$. Yet the additional rows $B_1,\ldots,B_q$ give
\[
   B_i(F_{2h+1})=
   \begin{cases}
     2h+1,&i+h=q,\\
     0,&i+h\ne q .
   \end{cases}
\]
This anti-diagonal matrix is invertible. The upper rank is attained at this choice for the fixed $j$. The case $q=0$ already follows from the bounds.

The triangular construction of the $F_d$ involves only polynomial operations on the $c_i$. Thus for each $j$ some minor of the required size is a nonzero polynomial in the parameters. The product of these finitely many minors is nonzero as a polynomial. Off its zero set all ranks attain their upper bounds.
\end{proof}

\topic{What the comparison permits}
For $\sigma=0$ the last coordinate appears at level $k$. Generically it appears at level $\lceil k/2\rceil$. The largest amplification exponents in \eqref{eq:rate} are therefore $2k$ and $2\lceil k/2\rceil$. Distinct choices of $\sigma$ give distinct spaces $\Dc_\sigma$. By Theorem~\ref{t:rank} the same signal of degree $m$ cannot belong to both spaces. Thus these rates compare different signal classes. The constants need not remain uniform near exceptional parameter values.

\noindent
Equivalently, let $\nu_*=\min\{j:E_j=\Dc_\sigma^*\}$. In the coefficient norm, the optimal error for the entire vector is of order $\min(1,\varepsilon R^{2\nu_*})$. Indeed the common design in Theorem~\ref{t:rates} recovers every coordinate at least this accurately, and some coefficient functional lies outside $E_{\nu_*-1}$ since the coordinate functionals span the dual.

\pp
\section{A fifth-order example and a benchmark}
\label{sec:example}
At degree five the first separation in \eqref{eq:generic} occurs. Take $\sigma(r)=a/r^2$. For $\Psi(z)=z+a/z^2$ the nonconstant basis elements are
\[
    F_1(y)=y,\qquad F_3(y)=y^3-3a,\qquad F_5(y)=y^5-5ay^2.
\]
The even term in $F_5$ is essential when $a\ne0$. It cancels the growing term $5ar^2$ in the shifted mean of $y^5$. For $P=b_0+b_1 F_1+b_3 F_3+b_5 F_5$, the center $a/r^2+u/r^4$ gives
\begin{equation}\label{eq:five}
       A(r,u)P=b_0+5u b_5+r^{-2}(a b_1+3u b_3)+O(r^{-4}).
\end{equation}
Every limiting mean misses $b_1,b_3$. At the next order the intercept and slope in $u$ reveal both if $a\ne0$. For $a=0$, the first appearance of $b_1$ is $u b_1/r^4$. The error for $b_1$ then grows as $\varepsilon R^4$ until the coefficient bound takes over.

\begin{center}
\begin{tikzpicture}[x=1.43cm,y=.59cm,font=\small]
 \foreach \offset/\titletext in {0/{Centered},5.1/{Generic}}{
 \begin{scope}[shift={(\offset,0)}]
 \node at (1.5,7.75) {\textsc{\titletext}};
 \foreach \h in {2,3,4,5,6}{\draw[grayline!50,thin] (0,\h)--(3.95,\h);\node[left] at (0,\h) {\scriptsize\h};}
 \draw[ax] (0,1.4)--(0,6.8);
 \draw[ax] (0,1.4)--(4.2,1.4);
 \foreach \i in {0,1,2,3,4}{\node[below] at (.17+.9*\i,1.4) {\scriptsize\i};}
 \node at (1.9,.05) {\footnotesize Level $j$};
 \end{scope}}
 \draw[deep,line width=.95pt] (.17,2)--(3.77,6);
 \draw[teal,line width=.95pt] (5.27,2)--(7.07,6)--(8.87,6);
 \foreach \j in {0,1,2,3,4}{
 \fill[deep] (.17+.9*\j,2+\j) circle (1.9pt);
 \fill[teal] (5.27+.9*\j,{min(6,2+2*\j)}) circle (1.9pt);}
\end{tikzpicture}
\captionof{figure}{Dimension of $E_j$ at degree nine ($k=4$). Both models start with two observable coordinates and end with six. The earliest level with full rank is four on the left and two on the right. Lines only guide the eye.}
\label{fig:ranks}
\end{center}

\topic{A benchmark using both readings}
In the centered class $P=b_0+\sum_{d\ {\rm odd}} b_d y^d$, \eqref{eq:rows} gives $G_j(P)=(m-2j)b_{m-2j}$. Thus the error for an odd coefficient $b_d$ from means obeys
\[
           \Ec_{b_d}(R,\varepsilon)\asymp\min(1,\varepsilon R^{m-d}).
\]
If both individual readings are available with the same absolute error bound, the corresponding rate is $\min(1,\varepsilon R^{-d})$. Indeed take $u=0$ at $k+1$ distinct radii $\lambda_i R$. Half-differences have errors at most $\varepsilon$ and matrix $(\lambda_i^d)$ on the unknowns $R^d b_d$. Factoring $\lambda_i$ from row $i$ leaves an invertible Vandermonde matrix in $\lambda_i^2$. Conversely $|s\pm r|\le 3R$ throughout the allowed band for large $R$, so the two polynomials $\pm\min(1,\varepsilon/(3R)^d)y^d$ can both give zero data. This proves both bounds.

\noindent
For example, when $m=3$ and $d=1$, the two rates before saturation are $\varepsilon R^2$ and $\varepsilon/R$. Moving closer to the pole makes the missing coefficient harder to see in the mean and easier to see in the difference.

\pp
\section{Applications and testable questions}
\label{sec:use}
The following proposals concern measurement and computation. The preceding results establish what is possible in explicit mathematical models. They provide no experimental evidence about any particular instrument.

\topic{Calibration near a simple pole}
Suppose a sensor returns $b+a/x$. Its background is $b$. If the two reciprocal coordinates have known center $s$, the mean is $M=b+as$ and the half-difference is $D=ar$. Consequently
\[
                        b=M-\frac{s}{r}D .
\]
A recording system that retains only $M$ cannot apply this correction for $s\ne0$ when $a$ is unknown. If each individual reading has absolute error at most $\varepsilon$, the corrected answer has error at most $\varepsilon$ for exact positions. Indeed the weights on the left and right readings are $(1+s/r)/2$ and $(1-s/r)/2$, both nonnegative and summing to one. A calibration experiment could compare this bound against the effect of uncertain positions.

\topic{Recovering a slope from a singular quotient}
If an instrument reports $f(x)/x$ and $f(x)=a+bx+O(x^2)$, the same formula estimates $f'(0)=b$. For bounded $s$ the residual error from the model is $O(1/r)$. Retaining only the mean leaves a term $as$. Thus a constant numerator may imitate a nonzero slope. This observation concerns measurements of the quotient itself. Dividing noisy measurements of $f$ by small inputs amplifies that noise and requires a different error model.

\topic{What should a device store?}
At order $m$, keeping both readings instead of one mean changes the unsaturated error bound for each odd coefficient by a factor of order $R^m$ in the centered model. The comparison holds at fixed absolute precision. Storage costs also depend on dynamic range. Individual readings can be of order $R^m$, so rounding before averaging may already consume the apparent gain. A direct test would use the cubic example of Section~\ref{sec:data} with two radii $R,2R$ and compare three records, namely full readings, rounded means and the limits alone.

\topic{A check with model error}
If an unknown remainder is bounded by $K|x|^\alpha$ for $\alpha>0$ near zero, the means in \eqref{eq:measurement} acquire errors at most $K(2/R)^\alpha$ for large $R$, since $|s\pm r|\ge R/2$. Adding this quantity to $\varepsilon$ gives a valid upper bound in \eqref{eq:rate} up to a constant factor. At level $j$, the contribution from that bound tends to zero when $\alpha>2j$.

\topic{Two questions for further work}
First, suppose the center in \eqref{eq:measurement} is known only to within $\eta$. For bounded centers, the derivative estimate in Section~\ref{sec:class} gives additional mean error $O(\eta R^{2k})$ for $\eta\le1$. This yields an upper bound by enlarging $\varepsilon$ in Theorem~\ref{t:rates}. What matching lower bounds hold if the errors arise from a single unknown displacement in the original $x$ coordinate? Such errors are linked across radii.

Second, Proposition~\ref{p:tail} bounds the limiting rank for a class of real powers and logarithms. Which error rates replace \eqref{eq:rate} at finite radii when the orders are real and two exponents approach each other? The inverse of a sampling matrix may grow large even when its rank is unchanged. A useful result would give bounds uniform in both the gap and $R$.

\pp
\section{Scope, related work and contributions}
\label{sec:scope}
The geometric question in \eqref{eq:proposal} has three distinct answers. As an ordinary number, $w$ cannot invert zero. As a projective point, it can denote the vertical axis. As a paired reciprocal, it spans the direction removed by a symmetric mean. In this last interpretation $w$ records what must be supplied to move from a single finite answer back to a family of quotients. Theorem~\ref{t:rank} measures how much of that reconstruction remains possible for higher powers.

\topic{Relation to earlier work}
Carlstr\"om's wheels \cite{wheel} study division in a different algebraic setting. Here ordinary scalar arithmetic is unchanged. Split-complex multiplication, the real projective line and inverse linear relations are standard constructions \cite{kisil,lozano,berger}. Saitoh's proposed convention \cite[Eq.~(1.1)]{saitoh} also associates the derivative with division at a point. Equation~\eqref{eq:at0} derives it by an ordinary limit. Vindas and Estrada \cite[Def.~6.1]{vindas} study symmetric point values in distribution theory. The means here use finite real samples.

The Laurent coefficient in Section~\ref{sec:fp} and the basis in Section~\ref{sec:class} have classical antecedents \cite{galapon,gessel,jung}. Our worst-case formulation follows the optimal recovery framework with bounded observation errors \cite{foucart}. The specific questions investigated here are the classification of common domains for moving pairs, the number of independent limit values and the successive ranks and error rates before the limit. These statements are offered for assessment without a claim of priority.

\topic{Origin and chronology}
Luis Henrique Sacchi Guadagnin proposed the analogy with $i$, the simultaneous retention of the two divergent signs, the zero mean, the vertical axis and the gain or loss of a dimension. The italicized quotations in Sections~\ref{sec:pair} and \ref{sec:jets} reproduce his questions from the discussion of 20 December 2026 with mathematical typography adjusted. The retrospective OSF record \cite{record} documents the earlier questions and program. The classification and quantitative analysis in this paper were developed subsequently. The registration does not establish their priority.

The author's earlier manuscripts \cite{first,second} address matching two distances and inferring a constant with an uncertain origin. The present model allows deliberate selection of known reciprocal centers and asks which coefficients, beyond the constant, are observable. The elementary paired model is repeated for continuity. All proofs here are self-contained.

\topic{Limits of the interpretation}
The reading plane has two real coordinates. A projective direction takes one local coordinate. The experiment counts independent linear functionals. None of the constructions changes the dimension of physical space. The equations in \eqref{eq:proposal} survive as questions about those maps. The set membership in Section~\ref{sec:relation} is the most one can assert about the product using only the value of a differentiable numerator at zero.

\topic{Use of artificial intelligence}
At Guadagnin's request, OpenAI's ChatGPT selected the mathematical models, formulated the results, generated the proofs and examples, searched for related work, wrote and ran the verification code, and drafted and typeset the manuscript. The attribution to Guadagnin concerns the originating ideas and questions. The mathematical development and exposition are AI-generated. Independent expert review of correctness and novelty remains outstanding.

\pp
\phantomsection\section*{Verification and declarations}
\addcontentsline{toc}{section}{Verification and declarations}
\noindent
The verification script {\fontencoding{OT1}\ttfamily check\_reciprocal\_axis.py} uses exact integer and rational arithmetic. It constructs the basis \eqref{eq:faber}, expands the two samples directly, checks the limits and the dependence on $u$ through order $r^{-2k}$, and computes ranks for odd degrees $1$ through $15$. It also tests \eqref{eq:freedom} through degree nine by series inversion. The entries below are dimensions of $E_0,E_1,\ldots,E_k$, in that order.
\begin{center}
\small
\begin{tabular}{@{}rcll@{}}
\toprule
$m$ & $\dim\Dc_\sigma$ & $\sigma=0$ & $c_0=0,\ c_i=(-1)^i(i^2+1)$ for $i\ge1$\\
\midrule
 3 & 3 & $2,3$ & $2,3$\\
 5 & 4 & $2,3,4$ & $2,4,4$\\
 9 & 6 & $2,3,4,5,6$ & $2,4,6,6,6$\\
15 & 9 & $2,3,4,5,6,7,8,9$ & $2,4,6,8,9,9,9,9$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The checks test particular identities and examples. The proofs do not depend on them. No empirical datasets or human participants were involved. The author reports no funding and no relevant financial or nonfinancial competing interests.

\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection
\endgroup
\end{document}